\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{crossblue}{RGB}{24,70,146}
\definecolor{citegreen}{RGB}{0,104,74}
\definecolor{urlpurple}{RGB}{117,40,145}
\usepackage[
  colorlinks=true,
  linkcolor=crossblue,
  citecolor=citegreen,
  urlcolor=urlpurple,
  breaklinks=true,
  pdftitle={Linear independence of Lambert sums for arbitrary disjoint sets of primes},
  pdfauthor={twinheterodox}
]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\kv}{\mathbf{k}}
\newcommand{\omv}{\boldsymbol{\omega}}
\newcommand{\CC}{\mathcal{C}}
\newcommand{\TT}{\mathcal{T}}
\newcommand{\good}{\mathcal{G}}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sgn}{sgn}

\title{Linear independence of Lambert sums\\
       for arbitrary disjoint sets of primes}
\author{twinheterodox\\{\small Prepared with Codex}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Fix an integer \(b\ge2\) and finitely many disjoint infinite sets of
primes. Prescribe how many distinct primes to take from each set,
taking at least one prime in total, and sum \(1/(b^m-1)\) over the
products \(m\) so obtained. We prove that all these sums, together
with \(1\), are linearly independent over \(\Q\), without any density
or reciprocal-sum condition on the sets. In particular, for any
disjoint infinite lists of red and blue primes, the base-two sums over
red-red, red-blue and blue-blue unordered pairs of distinct primes
are linearly independent together with \(1\). The mixed red-blue sum
is therefore irrational.
\end{abstract}

\section{Can the mixed sum be rational?}\label{sec:intro}

Take two disjoint infinite sets of primes, one red and one blue.
Sum \(1/(2^{pq}-1)\) over unordered pairs of distinct primes. Our
one-class theorem \cite[Theorem~1]{classes}, applied in turn to the
red list, the blue list and their union, shows that the red-pair sum,
the blue-pair sum and the all-pairs sum are each irrational. Subtract
the first two sums from the third. What remains is the sum over pairs
with one prime of each color. Could it nevertheless be rational?
The three irrationalities do not decide the question. We prove that
the mixed sum is irrational. In fact, no nonzero rational combination
of the red-red, red-blue and blue-blue sums is rational.

The distinction applies to products of any length at any integer
base \(b\ge2\). For one arbitrary infinite set of primes, we proved
in \cite[Theorem~1]{classes} that the sums over products of \(j\)
distinct primes, one sum for each \(j\ge1\), are linearly independent
together with \(1\). For several disjoint sets \(\CC_i\), we could
distinguish the number of factors from each set under a common growth
hypothesis: for some \(\delta>0\),
\[
 H_i(x):=\sum_{\substack{p\le x\\p\in\CC_i}}\frac1p
       \ \ge\ \delta\log\log\log x
 \qquad\text{for every \(i\) and all sufficiently large \(x\)}.
\]
There was also a sparse case. If every class occurring in a proposed
relation has finite reciprocal sum, the signed sparse Lambert theorem
\cite[Theorem~1]{sparse} already rules out the relation, as we
observed in \cite[\S2]{classes}. Here we require only infinitude and
disjointness.

For an example outside both criteria, let \(p_j\) be the \(j\)th
prime. Color \(p_2,p_4,p_8,p_{16},\ldots\) blue and all other primes
red. Since \(p_{2^j}\ge 2^j\) for \(j\ge1\), the blue reciprocal sum
is at most \(\sum_{j\ge1}2^{-j}=1\), so blue fails the common growth
hypothesis. Removing the blue primes from Euler's divergent sum of
prime reciprocals leaves a divergent red sum. Even with the blue
prime fixed at \(q=3\), or at any one blue prime \(q\), the mixed
exponents \(pq\) have reciprocal sum
\[
 \sum_{p\ {\rm red}}\frac1{pq}=\frac1q\sum_{p\ {\rm red}}\frac1p
 =\infty .
\]
Thus the signed sparse theorem does not apply to the mixed sum
either: it is the reciprocal sum of the \emph{exponents} that would
need to be finite.

For the general statement, let \(\kv=(k_1,\ldots,k_r)\) be a vector
of nonnegative integers. Let \(A_{\kv}\) consist of the squarefree
positive integers having exactly \(k_i\) prime factors from \(\CC_i\)
for each \(i\), and no prime factor outside
\(\bigcup_{i=1}^r\CC_i\). Put
\begin{equation}\label{eq:lambert}
 L_{\kv}(b)=\sum_{m\in A_{\kv}}\frac1{b^m-1}.
\end{equation}
The sets need not exhaust the primes. The zero vector gives only
\(m=1\), hence a rational sum, and we exclude it.

\begin{theorem}\label{thm:main}
Let \(b\ge2\) be an integer and let \(\CC_1,\ldots,\CC_r\) be
pairwise disjoint infinite sets of primes, with \(r\) finite.
Then \(1\) and the numbers \(L_{\kv}(b)\) for all
\(\kv\ne\mathbf 0\) are linearly independent over \(\Q\).
\end{theorem}

\begin{corollary}\label{cor:pairs}
For disjoint infinite prime sets \(R\) and \(B\), put
\[
 S_{RR}=\sum_{\substack{p,q\in R\\p<q}}\frac1{2^{pq}-1},
 \qquad
 S_{RB}=\sum_{\substack{p\in R\\q\in B}}\frac1{2^{pq}-1},
 \qquad
 S_{BB}=\sum_{\substack{p,q\in B\\p<q}}\frac1{2^{pq}-1}.
\]
Then \(1,S_{RR},S_{RB},S_{BB}\) are linearly independent over \(\Q\).
In particular \(S_{RB}\) is irrational.
\end{corollary}

\begin{proof}
Take \(b=2\) and list \(R\) before \(B\) in
Theorem~\ref{thm:main}. Each mixed pair has a unique red member,
so the three sums, counting each unordered pair once, are
\[
 (S_{RR},S_{RB},S_{BB})
   =\bigl(L_{(2,0)}(2),L_{(1,1)}(2),L_{(0,2)}(2)\bigr).
\]
Restrict the theorem to these three patterns and \(1\). In particular
\(S_{RB}\in\Q\) would give a relation involving just \(S_{RB}\) and \(1\).
\end{proof}

The inequalities \(p<q\) prevent double counting within one color.
Prescribing the color of the \emph{smaller} prime in a mixed pair is
a different problem: Theorem~\ref{thm:main} counts factors by class,
not by their order of size.

\begin{corollary}\label{cor:countable}
The conclusion of Theorem~\ref{thm:main} holds for countably many
pairwise disjoint infinite prime classes and nonzero patterns of
finite support, with no other prime factors allowed.
\end{corollary}

\begin{proof}
A linear relation mentions only finitely many patterns. Keep the
finitely many classes on which at least one of them has positive
count. Each sum in the relation is unchanged: its products already
consist entirely of primes from the positive-count classes of its
pattern. Theorem~\ref{thm:main} applies to the retained classes.
\end{proof}

\section{From squarefree divisors to integer tails}\label{sec:tails}

In our earlier paper \cite[\S2]{classes} we counted the divisors of
\(n\) having the prescribed number of primes from each set. This
count enters because \(1/(b^m-1)=\sum_{l\ge1}b^{-lm}\): an exponent
\(n\) occurs on the right exactly when \(m\mid n\).
Write \(\omega_i(n)\) for the number of distinct prime divisors of
\(n\) in \(\CC_i\), and \(\omv(n)=(\omega_i(n))_{i=1}^r\).
If \(3,7\) are red and \(5\) is blue, for instance, the mixed divisors
of \(3^2\cdot5\cdot7\) are \(15\) and \(35\). The second copy of
\(3\) gives no new squarefree divisor. In general we choose \(k_i\)
of the \(\omega_i(n)\) available primes from each set. Grouping by
\(n=lm\) in \eqref{eq:lambert} gives
\begin{equation}\label{eq:binomial}
 L_{\kv}(b)=\sum_{n\ge1}b^{-n}
                \prod_{i=1}^r\binom{\omega_i(n)}{k_i}.
\end{equation}
All the series here converge absolutely; in particular
\(\sum_i\omega_i(n)\le\log n/\log 2\). A finite comparison of this
coefficient with direct divisor counts is included in the
\hyperref[par:checker]{accompanying checker}.

The products \(\prod_i\binom{X_i}{k_i}\) form a basis of
\(\Q[X_1,\ldots,X_r]\), by triangularity with respect to the ordinary
monomials. The constant polynomial \(1\) contributes
\(\sum_{n\ge1}b^{-n}=1/(b-1)\). Hence Theorem~\ref{thm:main} is
equivalent to
\begin{equation}\label{eq:goal}
 S_F:=\sum_{n\ge1}b^{-n}F(\omv(n))\ \notin\Q
 \qquad\text{for every nonconstant }F\in\Q[X_1,\ldots,X_r].
\end{equation}
Indeed, a nonconstant \(F\) has a nonzero basis coefficient at a
nonempty pattern, so rationality would give a nontrivial relation by
\eqref{eq:binomial}. Conversely, a nontrivial relation with \(1\)
would give a rational value for such a polynomial. In degree one,
after removing the constant and clearing denominators, the weights
are bounded integers on the primes. This case also follows from
Jha's additive-function theorem \cite[Theorem~1.1]{jha}, or from
\cite[Theorem~3]{powers} with period one. The proof below includes
that degree.

Suppose \(S_F\in\Q\). Discard the variables absent from \(F\): by
uniqueness of its basis expansion, their counts are zero in every
pattern with nonzero coefficient. Henceforth \(r\) counts only the
remaining, \emph{occurring} classes. Put \(d=\deg F\ge1\).
Multiply \(F\) by one positive integer so that its coefficients in
both bases and its series value \(S_F\) are integers. For every
integer \(m\ge0\), the tail starting at \(m\) is then an integer:
\begin{equation}\label{eq:integer-tail}
 \TT(m):=\sum_{k\ge1}b^{-k}F(\omv(m+k))
      =b^mS_F-\sum_{n=1}^m b^{m-n}F(\omv(n))\ \in\Z.
\end{equation}
We call \(k\) the \emph{depth} of the argument \(m+k\) in this tail.

\paragraph{When all occurring classes have finite reciprocal sum.}
For \(m\in A_{\kv}\), let \(a_m\) be the binomial-basis coefficient
of \(F\) at \(\kv\), including the constant coefficient at \(m=1\).
Put \(a_m=0\) off these sets. By \eqref{eq:binomial},
\(S_F=\sum_m a_m/(b^m-1)\).
If \(H_i=\sum_{p\in\CC_i}1/p<\infty\) for every occurring \(i\), then
\[
 \sum_{m\in A_{\kv}}\frac1m
       \le \prod_{i=1}^r\frac{H_i^{k_i}}{k_i!}.
\]
Each choice of distinct primes from class \(i\) occurs in \(k_i!\)
orders in the expansion of \(H_i^{k_i}\). Only finitely many patterns
have nonzero coefficient, so \(\sum_m|a_m|/m<\infty\).
Some nonempty pattern has nonzero coefficient. Fix all but one of its
primes and vary the last one in its infinite class. This gives
infinitely many products, and the patterns are disjoint, so \((a_m)\)
has infinite support.

The signed sparse theorem \cite[Theorem~1]{sparse} says that for an
integer sequence with \(\sum_m|a_m|/m<\infty\), its Lambert sum at
base \(b\) is rational if and only if the support is finite. This
contradicts rationality of \(S_F\). The signed conclusion matters:
the unit-coefficient reciprocal-summability criterion discussed in
\cite{sparse} (see Erd\H{o}s \cite[p.~222]{erdos} and Cook
\cite[Appendix~A]{cook}) concerns a single positive subseries.

\paragraph{What if different classes supply primes at different scales?}
We may now assume that at least one occurring class has divergent
reciprocal sum. We will combine integer tails \eqref{eq:integer-tail}
with signs. Congruences will cancel the first depths and prescribe
many prime divisors at one surviving argument. To estimate the other
divisors we will average over a progression in a sampling interval.
That interval must be long compared with the modulus of the
congruences.

Suppose the red primes supply enough divisors to prescribe, but blue
primes only become plentiful much later. Insisting on a pool of each
color at the red scale may fail. Simply waiting for blue has a cost:
the sampling scale could grow without any bound in terms of the
depths we have arranged to cancel. Nor can we declare a class scarce
and then enlarge the interval for another class without checking
again. Primes beyond the old interval can divide arguments in the
new one.

We fix the required pool size in advance and keep each pool once
found. Whenever another class supplies a pool within the proposed
sampling range, we record it, enlarge the interval to leave room for
the extra congruences, and test the remaining classes again. Each
enlargement adds a class, so there are only finitely many. At the
final interval, a class still short of a pool has few large primes
that could divide the selected argument. We can handle its small
primes by congruences and avoid those few large primes on most
samples. Only then do we choose which count to impose in that class.

\paragraph{Why aim at a half-integer?}
Consider the unscaled mixed-pair coefficient \(xy\), where \(x\)
and \(y\) count red and blue prime divisors. Suppose red supplies a
pool and we can fix the blue count at the selected argument. Fixing
it at zero would erase the coefficient. Fix it at one instead: every
distinct red divisor now makes one mixed pair with that blue prime.
At depth five in base two, prescribe sixteen distinct red prime
divisors. If there are \(z\) additional red prime divisors, the term
at that depth is
\[
 2^{-5}(16+z)\cdot1=\frac12+2^{-5}z.
\]
The sixteen forced pairs contribute exactly \(16/2^5=1/2\); the
extra pairs and the terms from other positions still have to be
estimated. At depth \(k\), prescribing \(2^{k-1}\) red divisors gives
the same forced contribution.

We will use increasing depths. For a general polynomial we choose
the fixed counts so that a nonconstant polynomial survives, then tune
its leading term to approach \(1/2\) or \(-1/2\) after the depth
weight. This replaces the amplification of a fluctuation in
\cite[\S\S2--5]{classes}. It is not enough for the \emph{mean} of
a signed integer to approach \(1/2\): an integer taking the values
zero and one equally often already has that mean. We will make the
\emph{mean absolute error} from a half-integer tend to zero on a set
of samples whose probability tends to one. Every integer is at least
\(1/2\) away from that half-integer.

\section{Finding the pools and choosing the counts}\label{sec:supply}

Relabel so that \(\CC_1\) occurs in \(F\) and has divergent reciprocal
sum. We will cancel \(K=4g\) depths in blocks of four. At base two
each block of four canceled depths reduces the remaining geometric
weight by a factor \(1/16\). The signed array in
Section~\ref{sec:rows} needs only twelve choices per block, so the
number \(s=12^g\) of tails leaves the saving
\begin{equation}\label{eq:row-saving}
 s\,2^{-K}=(12/16)^g.
\end{equation}
In particular we know how many rows to budget for before we choose
any primes.

Let \(K\) run through large multiples of four, eventually along a
subsequence. We retain depths \(\kappa\) through \(J\) for estimation.
Put
\[
 \kappa=K+1,\qquad M=s^2,\qquad L=K^3,\qquad J=K^4,\qquad
 D=\lceil\exp(K^2)\rceil .
\]
We seek primes larger than \(D\). For each class supplying a pool,
we need \(M\) primes per row and another block for the selected
argument. Budget for both by fixing the quota
\begin{equation}\label{eq:quota}
 N=sM+(d+1)b^\kappa+1.
\end{equation}
Thus \(\log N=O_{b,d}(K)\), independently of which classes we will
use. Write
\[
 Y(K)=\exp(\exp(L/4)),\qquad S_j=\exp(\exp(4^jL))\quad(j\ge0).
\]
The \(S_j\) are possible sampling endpoints for the same \(K\).
All logarithms are natural. Implicit constants may depend on the
fixed base, polynomial and classes, but not on a row or a sample.

\paragraph{The first pool.}
We use the one-class subsequence argument of \cite[\S3]{classes}.
Let \(\pi_1(x)\) count the primes up to \(x\) in \(\CC_1\). If
\(\pi_1(x)\le\sqrt{x}\) eventually, the contribution of
\(2^t<p\le2^{t+1}\) to the reciprocal sum would be \(O(2^{-t/2})\).
Thus \(\pi_1(x)>\sqrt{x}\) for arbitrarily large \(x\).
Take the least multiple of four \(K\) with \(Y(K)\ge x\). For large
such \(K\),
\[
 \pi_1(Y(K))>\sqrt{Y(K-4)}>D+N,
\]
since \(\log\sqrt{Y(K-4)}=\tfrac12\exp((K-4)^3/4)\) and
\(\log(D+N)=O(K^2)\). Discarding primes at most \(D\) leaves at least
\(N\) primes in \((D,Y(K)]\) for an unbounded sequence of \(K\).

\paragraph{Retesting the supply.}
For each such \(K\), record a pool of \(N\) of these primes from
\(\CC_1\), call its class usable, and start at endpoint \(S_0\).
Keep \(K,D,N\) fixed throughout the following procedure. At \(S_j\)
test the classes not yet usable:
\begin{itemize}
\item If each has fewer than \(N\) primes in \((D,3S_j]\), stop.
\item Otherwise choose one class with at least \(N\) primes there.
Record a pool of \(N\) of them, add the class to the usable ones,
and move to \(S_{j+1}\). Repeat the test at this new endpoint.
\end{itemize}
We enlarge after every addition, including the last one if all classes
have become usable. The factor \(3\) in the test covers the arguments
to be sampled, not just the endpoint.

Let \(S=S_t\) at stopping, \(U\) be the usable indices, \(E\) the
remaining indices, and \(\ell=\log\log S\). Since \(t\le r-1\),
\begin{equation}\label{eq:endpoint}
 L\le\ell\le4^{r-1}L.
\end{equation}
The two supply bounds we need concern different intervals:
\begin{equation}\label{eq:pools}
 \begin{aligned}
 i\in U:&\quad \text{the pool lies in }(D,P],
                  \qquad P=3\exp(\exp(\ell/4));\\
 i\in E:&\quad \#\bigl(\CC_i\cap(D,3S]\bigr)<N .
 \end{aligned}
\end{equation}
If \(t=0\), the first pool ends at \(Y(K)\). If \(t\ge1\), every
pool endpoint is at most \(3S_{t-1}=P\), since we recorded each new
pool \emph{before} enlarging. In contrast, the shortage in the
second line holds at the \emph{final} endpoint by the stopping test.
We do not assert that a class in \(E\) has finite reciprocal sum.
Multiplying \(\log\log S_j\) by four at each enlargement leaves room
for the product of the chosen primes. A bounded additive increase
could leave \(\log S_j\) comparable to \(\log S_{j+1}\), too little
room if many chosen primes are near the old endpoint.

\paragraph{Keeping positive degree.}
Pass to an unbounded subsequence with \(U,E\) fixed; there are only
finitely many partitions. Write
\[
 F(X_U,X_E)=\sum_\alpha X_U^\alpha A_\alpha(X_E),
 \qquad e=\max\{|\alpha|:A_\alpha\ne0\},
\]
where \(|\alpha|\) is the total degree of the indicated monomial
in the usable variables. Because \(U\) contains the occurring
index \(1\), we have \(e\ge1\). Choose a nonzero \(A_\alpha\) with
\(|\alpha|=e\). There exists \(\mathbf j\in\{0,\ldots,d\}^{E}\)
at which this coefficient does not vanish. Indeed a polynomial of
individual degrees at most \(d\) cannot vanish on a product of
\(d+1\) distinct points in each coordinate unless it is zero:
fix all but one variable, use the univariate root bound, and repeat
for the coefficients. Consequently
\[
 Q(X_U)=F(X_U,\mathbf j)
\]
has degree \(e\), which can be smaller than \(d\). If \(E\) is empty
there is no substitution to make. Apply the same grid argument to
the top homogeneous part \(Q_e\) to obtain
\(v\in\{1,\ldots,d+1\}^{U}\) with \(c=Q_e(v)\ne0\). Testing just
the diagonal would not suffice for a general form. Our scaling of
\(F\) makes \(c\) an integer.

For each \(i\in E\) choose \(j_i\) distinct fixed primes in \(\CC_i\).
Let \(h\) be the product of all these primes, or \(1\) for the empty
product. Then \((\omega_i(h))_{i\in E}=\mathbf j\), and \(h+J<D\)
for all sufficiently large \(K\) on the subsequence. To tune the
contribution with weight \(b^{-\kappa}\), set
\begin{equation}\label{eq:tuning}
 T=\left\lfloor\left(\frac{b^\kappa}{2|c|}\right)^{1/e}\right\rfloor .
\end{equation}
In the pool of each \(i\in U\), \emph{mark} \(Tv_i\) primes for the
selected argument and \emph{reserve} \(M\) primes for each of the
\(s\) rows, all distinct. These choices fit \eqref{eq:quota}:
\(e\ge1\), \(|c|\ge1\) and \(v_i\le d+1\) give
\(Tv_i\le(d+1)b^\kappa\). We needed the partition to choose the
specialization, but not to set the quota.

\section{Building the signed rows and their denominators}\label{sec:rows}

We combine signed, dilated tails following Tao and Ter\"av\"ainen
\cite[\S5]{tt}. In our product construction \cite[\S\S2--4]{products}
we balanced the prime factors lost on division and prescribed factors
at one surviving argument. In \cite[\S3]{classes} we balanced the
losses in each class separately. Here only the classes in \(U\) can
supply primes for that task.

Put \(A=D!\). Each row \(u\) provides an integer pair
\((\xi_u,\eta_u)\) and a sign \(\sigma_u\). For common integers
\(a,n\) to be chosen, put \(q_u=a+A\xi_u\) and \(B_u=A\eta_u\).
The starting points and the signed sum we study are
\begin{equation}\label{eq:signed}
 m_u=\frac{n-B_u}{q_u},\qquad
 I(n)=\sum_{u=0}^{s-1}\sigma_u\TT(m_u).
\end{equation}
We will make all \(m_u\) positive integers, so \(I(n)\) will be an
integer by \eqref{eq:integer-tail}. We want its first \(K\) depths to
cancel exactly. At depth \(\kappa\), one term is to contribute
\(b^{-\kappa}cT^e\), up to small mean absolute error on the samples
with the prescribed remaining-class counts. This target tends to a
half-integer. The ordinary terms must have small total contribution
in mean absolute value.

To arrange the cancellations, observe that
\begin{equation}\label{eq:numerator}
 q_u(m_u+k)=n+\rho_{u,k},\qquad
 \rho_{u,k}=ka+A\delta_{u,k},\qquad
 \delta_{u,k}=k\xi_u-\eta_u .
\end{equation}
At an early depth, rows with equal projections \(\delta_{u,k}\)
have equal numerators. We want their signs to sum to zero. To cancel
\(F\) of the \emph{quotient} counts we must also arrange equal
losses on division, class by class. From a numerator with three red
and two blue prime divisors, losing one red gives \(2\cdot2\) mixed
pairs; losing one blue gives \(3\cdot1\).

At a later depth we want \emph{distinct} projections. A prime of
\(q_w\) divides the numerator of row \(w\); the numerator of row
\(u\) at that depth differs from it by
\(A(\delta_{u,k}-\delta_{w,k})\). A prime coprime to \(A\) and larger
than the nonzero projection difference in absolute value cannot
divide both. This will keep row primes out of the other retained
arguments at the same depth. We will also need to isolate the
selected position across \emph{different} depths.

Finally, taking all signed subsets of \(K\) directions would start
with \(2^K\) rows. At base two their absolute geometric weight beyond
depth \(K\) would be \(2^K\sum_{k>K}2^{-k}=1\). The coincidences
within each block of four in the next lemma give the saving
\eqref{eq:row-saving} instead.

\begin{lemma}\label{lem:array}
There are \(s\) rows \((\xi_u,\eta_u,\sigma_u)\), \(0\le u<s\), with
distinct nonnegative integers \(\xi_u\), \(0\le\eta_u\le K\xi_u\),
and \(\sigma_u\in\{-1,1\}\). Row zero is \((0,0,1)\). At every
\(1\le k\le K\) the signs sum to zero on each set of rows with the
same \(\delta_{u,k}\). At every fixed \(\kappa\le k\le J\) all
\(\delta_{u,k}\) are distinct. Moreover
\(\log(2+\max_u\xi_u)=O(K\log K)\).
\end{lemma}

\begin{proof}
We use the four-depth array of \cite[Lemma~4]{powers}, with the radix
chosen for the retained range as in \cite[\S3]{classes}. Its
direction-binomial construction comes from the signed arrays
described by Hajdu and Tijdeman \cite[\S2]{ht}. In subset-sum form,
toggling a vector reverses the sign and preserves projection along
that vector.

Take \(C=10(J+1)\). In the block beginning after \(l=4t\),
\(0\le t<g\), use four vectors of slopes \(l+1,\ldots,l+4\) with
first coordinates \((2,3,C,1)C^{2t}\), respectively. Form subset
sums across all blocks with sign \((-1)^{\text{size of subset}}\).
For \(1\le k\le K\), toggling the vector of slope \(k\) gives the
required cancellation at projection \(k\xi-\eta\).

Removing opposite copies at an identical pair preserves every signed
projection. In one block the vector of slope \(l+2\) equals the sum
of the vectors of slopes \(l+1\) and \(l+4\). After the opposite
copies at this sum cancel, those three vectors leave six digit pairs
in place \(C^{2t}\). Subtracting \(l\) times the first coordinate
from the second, the pairs are
\[
 (0,0),\ (1,4),\ (2,2),\ (4,10),\ (5,8),\ (6,12).
\]
The vector of slope \(l+3\) independently gives a zero or one in the
next first-coordinate place. Hence \(12^g\) rows remain with distinct
\(\xi_u<C^{2g}\). The empty subset gives row zero, and the slopes
give \(\eta_u\le K\xi_u\).

For \(K<k\le J\) put \(w=k-l\ge5\). The six low-place projection
digits are
\[
 0,\quad w-4,\quad 2w-2,\quad 4w-10,\quad 5w-8,\quad 6w-12.
\]
They are strictly increasing. The next digit is \(0\) or \(w-3\).
All digits lie in \([0,C)\), so there are no carries and the
projection determines the row. Finally \(2g\log C=O(K\log K)\).
\end{proof}

\phantomsection\label{par:checker}
\noindent\emph{Finite check of the array.}
The independent checker builds the rows directly from all \(2^K\)
subsets for \(K=4,8,12\). It checks every early projection fiber and
separation at every retained depth through \(J=K^4\), a total of
\(36{,}402{,}768\) retained row/depth positions. To reproduce these
and the other finite checks, extract the accompanying verification
archive \texttt{arbitrary-prime-classes-checks.zip}. From the root of
the extracted archive run
\begin{center}
\texttt{python3 checks/verify.py}
\end{center}
Only the Python standard library is needed. The reference output,
relative to the same root, is \texttt{checks/expected-output.txt}.

\paragraph{Isolating one position across depths.}
Select row zero at depth \(\kappa\), whose shift in
\eqref{eq:numerator} is \(\rho_*=\rho_{0,\kappa}=\kappa a\).
Use the separating expression
\begin{equation}\label{eq:separator}
 \beta_{u,k}=(k-\kappa)+\delta_{u,k}\qquad(\kappa\le k\le J).
\end{equation}
The coefficient \(1\) on \(k-\kappa\) suffices. Indeed
\(\delta_{u,k}\ge(k-K)\xi_u\) since \(\eta_u\le K\xi_u\).
Thus \(\beta_{u,k}>0\) for \(k>\kappa\); at \(k=\kappa\) it is
positive whenever \(u\ne0\), since row zero is the only row with
\(\xi_u=0\). It vanishes at \((0,\kappa)\).

For large \(K\), each of \(1+\xi_u\), \(|\xi_u-\xi_w|\),
\(\beta_{u,k}\) and \(|\delta_{u,k}-\delta_{w,k}|\) in the retained
range is strictly less than \(D\). Indeed all are bounded by
\(2(J+1)(1+\max_u\xi_u)=\exp(O(K\log K))<D\), using
Lemma~\ref{lem:array}. In particular a nonzero within-depth
difference, a positive \(\beta_{u,k}\), or \(1+\xi_u\) stays nonzero
modulo any chosen prime.

\paragraph{Choosing \(a\).}
Impose the congruences
\[
 \begin{aligned}
 a&\equiv 1       \pmod A,\\
 a&\equiv -A\xi_u \pmod p &&\text{if \(p\) is reserved for row \(u\)},\\
 a&\equiv A       \pmod p &&\text{if \(p\) is marked}.
 \end{aligned}
\]
The chosen primes are distinct and larger than \(D\). Thus the
Chinese remainder theorem gives one residue class modulo \(V\), the
product of \(A\) and all chosen primes. Since \(q_u\equiv1\bmod A\),
all its prime factors exceed \(D\). A prime common to \(q_u,q_w\)
for \(u\ne w\) would divide \(\xi_u-\xi_w\), a nonzero integer of
absolute value less than \(D\). Of the primes dividing \(V\), exactly
the reserves for \(u\) divide \(q_u\): at a mark we have
\(q_u\equiv A(1+\xi_u)\not\equiv0\bmod p\).

The pool endpoints in \eqref{eq:pools} now bound the modulus.
There are at most \(rN\) chosen primes, so
\begin{equation}\label{eq:V-size}
 \log V\le D\log D+rN\log P,\qquad
 \log\log V\le\ell/4+O(K).
\end{equation}
For the second inequality, \(\log(D\log D)=K^2+O(\log K)\) while
\(\ell\ge K^3\). Also \(\log P=\exp(\ell/4)+\log3\) and
\(\log(rN)=O(K)\). Since \(\log S=\exp(\ell)\), this gives
\(V^4=S^{o(1)}\).

Sample \(a\) uniformly on its progression in \((V^4,2V^4]\).
Then \(q_u\le3V^4\le3S\) for large \(K\), since \(\xi_u<D\le V\).
For \(p\nmid V\), divisibility of \(q_u\) picks one progression
index modulo \(p\). Among \(V^3+O(1)\) consecutive indices its
probability is \(1/p+O(V^{-3})\), uniformly in \(p\). We need only
the elementary upper bound
\begin{equation}\label{eq:recip-upper}
 \sum_{p\le x}\frac1p\ll 1+\log\log x\qquad(x\ge3).
\end{equation}
Indeed, with \(z=1/\log x\) the left side is at most
\(\exp(1)\sum_{p\le x}p^{-1-z}\). The latter prime sum without its
factor \(\exp(1)\) is at most
\(\log\prod_{p\le x}(1-p^{-1-z})^{-1}\le\log(1+1/z)\), by
comparison with \(\sum_{n\ge1}n^{-1-z}\le1+1/z\).

Sum the divisibility probabilities for \(p\le V\), \(p\nmid V\).
This costs \(O(1+\log\log V)\) per row, and an integer at most
\(3V^4\) has only \(O(1)\) distinct prime factors larger than \(V\).
By \eqref{eq:endpoint} and \eqref{eq:V-size}, the expected number of
unreserved distinct factors summed over the rows is \(O(sL)\),
including factors outside the occurring classes.

We must also exclude every prime from the remaining classes \(E\)
from \emph{every denominator}. Such a factor of a \(q_u\) would be
in \((D,3S]\) and outside \(V\). The final test in \eqref{eq:pools}
leaves at most \(rN\) candidates. The probability that any occurs in
any row is
\[
 O\bigl(srN(D^{-1}+V^{-3})\bigr)=o(1),
\]
since \(sN=\exp(O(K))\) and \(D\ge\exp(K^2)\). By Markov's
inequality at least half the samples have at most twice the mean
number of unreserved factors. We can therefore fix \(a\) with
\(O(sL)\) such factors in total and no factor from \(E\) in any
\(q_u\).

For \(i\in U\) let \(\nu_{u,i}=\omega_i(q_u)-M\) be the excess over
the reserves. We have \(\nu_{u,i}\ge0\) and \(K\nu_{u,i}\le M\)
eventually, because \(KsL=o(s^2)\). Assign \(\nu_{u,i}\) reserves
of \((u,i)\) to each depth \(1,\ldots,K\), disjointly across depths.
At each early depth these are to remain in the quotient, so that
exactly \(M\) distinct primes from class \(i\) will be lost. Write
\(\rad(q)\) for the product of the distinct primes dividing \(q\).
Choose \(t_u\bmod\rad(q_u)\) by prescribing
\[
 \begin{aligned}
 t_u&\equiv -k\pmod p &&\text{if \(p\mid q_u\) is assigned to depth \(k\)},\\
 t_u&\equiv  0\pmod p &&\text{for every unassigned \(p\mid q_u\)} .
 \end{aligned}
\]

\section{The progression of starting points}\label{sec:sample}

We extend the row congruences of \cite[\S3]{classes} by fixing residues
at small primes from \(E\). Impose
\begin{equation}\label{eq:n-crt}
 \begin{aligned}
 n&\equiv B_u+q_ut_u \pmod{q_u\rad(q_u)}
                      &&\text{for each row \(u\)},\\
 n&\equiv -\rho_* \pmod p &&\text{at each mark},\\
 n&\equiv h-\kappa \pmod p
                      &&\text{for \(p\le D\) in a class indexed by \(E\)}.
 \end{aligned}
\end{equation}
The moduli are pairwise coprime. Let \(W\) be their product. The
marks and the primes in the last line have combined product dividing
\(V\), since the small-prime product divides \(A=D!\). Each row
modulus is at most \(q_u^2\). Thus
\begin{equation}\label{eq:W-size}
 W\le V(3V^4)^{2s},\qquad
 \log\log W\le\ell/4+O(K),\qquad W=S^{o(1)} .
\end{equation}
Indeed \(\log W\ll s\log V\), so including all \(s\) rows adds only
\(\log s+O(1)=O(K)\) to the bound for \(\log\log V\) in
\eqref{eq:V-size}. This accounts for the full sampling modulus,
including when the last pool came from a much later endpoint than
the first.

Sample \(n\) uniformly on \eqref{eq:n-crt} in \((S,2S]\). There are
\(S/W+O(1)\) choices. Since \(B_u=A\eta_u=S^{o(1)}\) by
Lemma~\ref{lem:array} and \eqref{eq:V-size}, the starts
\(m_u=(n-B_u)/q_u\) are positive integers. Through depth \(J\) we
have \(m_u+k\le2S+J\le3S\). Dividing the first congruence of
\eqref{eq:n-crt} by \(q_u\) after subtracting \(B_u\) gives
\begin{equation}\label{eq:quotient}
 m_u\equiv t_u\pmod{\rad(q_u)} .
\end{equation}
The modulus before division contains the full factor \(q_u\) times
\(\rad(q_u)\), so \eqref{eq:quotient} holds even at primes occurring
to higher powers in \(q_u\).

\paragraph{Early depths.}
For \(1\le k\le K\) a prime of \(q_u\) divides \(m_u+k\) exactly
when it was assigned to \(k\), since those primes exceed \(J\).
For \(i\in U\), exactly \(\nu_{u,i}\) of the \(M+\nu_{u,i}\)
class-\(i\) primes of \(q_u\) thus divide the quotient. By
\eqref{eq:numerator},
\[
 \omega_i(n+\rho_{u,k})-\omega_i(m_u+k)=
 \begin{cases}
 M,&i\in U,\\
 0,&i\in E.
 \end{cases}
\]
The second line uses the absence of primes from \(E\) in \(q_u\).
The loss vector does not depend on the row. Rows with the same
\(\delta_{u,k}\) therefore have the same quotient count vector,
and Lemma~\ref{lem:array} gives
\begin{equation}\label{eq:early}
 \sum_u\sigma_u F(\omv(m_u+k))=0\qquad(1\le k\le K).
\end{equation}

\paragraph{Row primes and marks at retained depths.}
For \(\kappa\le k\le J\), \eqref{eq:quotient} excludes all primes
of \(q_u\) from \(m_u+k\). For \(p\mid q_w\) with \(w\ne u\), the
numerator \(n+\rho_{w,k}\) is divisible by \(p\), so
\[
 n+\rho_{u,k}\equiv A(\delta_{u,k}-\delta_{w,k})\not\equiv0\pmod p.
\]
The difference is nonzero by separation at this depth and has absolute
value less than \(D<p\) before multiplication by \(A\).
At a marked prime we instead have
\[
 n+\rho_{u,k}\equiv\rho_{u,k}-\rho_*
       \equiv A\beta_{u,k}\pmod p .
\]
By \eqref{eq:separator} and its strict size bound, this vanishes
exactly at \((0,\kappa)\). Marks are coprime to \(q_u\), so they all
divide the selected argument \(m_0+\kappa\) and none divides any
other retained argument.

\paragraph{Counts in the remaining classes.}
At each prime in the last line of \eqref{eq:n-crt} we have
\(q_u\equiv1\) and \(B_u\equiv0\bmod p\). Hence
\[
 m_u+k\equiv h+k-\kappa\pmod p .
\]
Throughout the retained range \(1\le h+k-\kappa<D\). For each
\(i\in E\) the count from primes \(p\le D\) at \((u,k)\) is therefore
exactly \(\omega_i(h+k-\kappa)\). These small counts sum to at most
\(\log(h+J)/\log2\). At the selected argument their vector is
\(\mathbf j\); at other depths it need not be \(\mathbf j\).

For any squarefree integer \(f\) coprime to \(W\), moving one place
in the sampling progression changes \(m_u+k\) by \(W/q_u\), which is
invertible modulo \(f\). Thus
\begin{equation}\label{eq:prob}
 \Pr(f\mid m_u+k)=\frac1f+O(W/S)
\end{equation}
uniformly in \(f\). Let \(\good\) be the event that no prime \(p>D\)
from a class indexed by \(E\) divides the \emph{selected argument}
\(m_0+\kappa\). Such a prime would be at most \(3S\) and outside
\(W\): the row denominators have no factor from \(E\), and the marks
belong to \(U\). There are at most \(rN\) candidates by
\eqref{eq:pools}. Summing \eqref{eq:prob} for this one argument gives
\begin{equation}\label{eq:good}
 \Pr(\good^c)\ll rN(D^{-1}+W/S)=o(1),
\end{equation}
since \(rN=\exp(O(K))\), \(D\ge\exp(K^2)\) and
\(W/S=S^{-1+o(1)}\).

On \(\good\) the \emph{full} count vector from \(E\) at
\(m_0+\kappa\) is exactly \(\mathbf j\). Its usable counts may include
prime divisors besides the marks.

For \(K=4\), \hyperref[par:checker]{\texttt{checks/verify.py}}
constructs a sample in which exactly two primes from the remaining
class divide the selected argument \(m_0+5\), namely \(3\) and \(7\).
A large prime from the same class divides the next argument, \(m_0+6\).
The sample still satisfies \(\good\). At ordinary
positions we use the small-prime count above and estimate the other
divisors without specializing \(F\).

\section{The half-integer contradiction}\label{sec:finish}

At a retained position let \(Y_i\) be the class-\(i\) count after
subtracting just the prescribed marks. Thus \(Y_i=\omega_i(m_u+k)\)
except that at \((0,\kappa)\) we subtract \(Tv_i\) for \(i\in U\).
Put \(Z=\sum_iY_i\). We first bound the moments of these background
counts, adapting the progression estimate of \cite[\S4]{classes}.

\begin{lemma}\label{lem:moments}
Uniformly over retained positions, the unconditional means satisfy
\[
 \E(1+Z)^t\ll (1+L)^t\qquad(1\le t\le d).
\]
\end{lemma}

\begin{proof}
Put \(R_0=S^{1/(4d)}\). An argument at most \(3S\) has only \(O_d(1)\)
distinct prime factors larger than \(R_0\), by taking the product of
such factors. Among primes of \(W\), only the small primes from \(E\)
can contribute after removal of the marks. Their count is at most
\(\log(h+J)/\log2\) on every sample.

For the remaining factors, bound their count by that of \emph{all}
dividing primes \(p\le R_0\) outside \(W\). Expand the \(t\)th power
of this last count over ordered prime tuples. Repeated primes in a
tuple impose the same condition only once. Thus the mean for the
tuple is \(1/f+O(W/S)\) by \eqref{eq:prob}, where \(f\) is the
product of its distinct primes. Grouping the main terms by the
equality pattern among the \(t\) primes bounds their sum by
\[
 O_d\!\left(\left(1+\sum_{p\le R_0}1/p\right)^t\right)
       \ll_d (1+\ell)^t
\]
using \eqref{eq:recip-upper}. The counting errors sum to
\(O_d(R_0^t W/S)\le S^{-3/4+o(1)}\). Adding the bounds for the other
factors proves the lemma, since \(\ell=O_r(L)\) and
\(\log(h+J)=O_h(1+\log K)\). No independence assumption enters the
moment bound.
\end{proof}

Return to the signed integer \(I(n)\) in \eqref{eq:signed}. Its first
\(K\) depths vanish by \eqref{eq:early}. We estimate the remaining
positions in three parts.

\paragraph{Beyond \(J\).}
For every sample,
\(\lvert F(\omv(m_u+k))\rvert\ll_F(1+\log(2S+k))^d\).
The absolute contribution beyond \(J\) over all rows is at most
\begin{equation}\label{eq:far}
 O_{F,b}\bigl(s b^{-J}(1+\log(2S)+J)^d\bigr)=o(1).
\end{equation}
For the bound, write \(k=J+l\) and sum using
\(\sum_{l\ge1}b^{-l}(1+l)^d<\infty\). For the limit, the logarithm
of the factor multiplying \(b^{-J}\) is \(O_{F,r}(K^3+\log J)\)
by \eqref{eq:endpoint}, whereas \(J=K^4\).

\paragraph{Ordinary retained positions.}
At every retained position other than \((0,\kappa)\), we evaluate
\(F\) entirely on the background counts. Use the global degree \(d\):
\(\lvert F(Y)\rvert\ll_F(1+Z)^d\). By Lemma~\ref{lem:moments}, the
sum of the \emph{unconditional} mean absolute contributions from
these positions is
\begin{equation}\label{eq:ordinary}
 O_{F,b}\bigl(s b^{-K}(1+L)^d\bigr)=o(1).
\end{equation}
The depth weights per row sum to \(O_b(b^{-K})\), and
\(s b^{-K}\le(12/16)^g\) by \eqref{eq:row-saving}.

\paragraph{The selected position on \(\good\).}
This row has sign \(+1\). On \(\good\), the counts from \(E\) at
\(m_0+\kappa\) are exactly \(\mathbf j\), and the usable counts are
\(Tv+Y_U\). The polynomial value there is \(Q(Tv+Y_U)\).
For \(T\ge1\) and nonnegative \(y\), monomial expansion gives
\[
 \bigl|Q(Tv+y)-cT^e\bigr|
      \ll_{Q,v} T^{e-1}\bigl(1+\textstyle\sum_{i\in U}y_i\bigr)^e .
\]
Only the degree-\(e\) part evaluated wholly on \(Tv\) contributes
\(e\) powers of \(T\), and its coefficient is \(Q_e(v)=c\).
Thus the expansion, like the tuning in \eqref{eq:tuning}, uses the
specialized degree \(e\), not the global degree \(d\). Bounding the
nonnegative background moment on \(\good\) by its unconditional
mean, we obtain
\[
 \E\!\left[\mathbf{1}_{\good}\,b^{-\kappa}
            \bigl|Q(Tv+Y_U)-cT^e\bigr|\right]
     \ll b^{-\kappa}T^{e-1}(1+L)^e
     \ll b^{-\kappa/e}(1+L)^e=o(1).
\]
Together with \eqref{eq:far} and \eqref{eq:ordinary}, this yields
\begin{equation}\label{eq:restricted}
 \E\!\left[\mathbf{1}_{\good}
       \left|I(n)-b^{-\kappa}cT^e\right|\right]=o(1).
\end{equation}
We have not estimated the amplified polynomial on \(\good^c\),
where the specialization need not hold.

Finally, let \(x=(b^\kappa/(2|c|))^{1/e}\). Since \(x\to\infty\)
and \(T=\lfloor x\rfloor\), the deterministic target satisfies
\[
 b^{-\kappa}cT^e
   =\frac{\sgn(c)}2\left(\frac{T}{x}\right)^e
   \ \longrightarrow\ \frac{\sgn(c)}2 .
\]
But \(I(n)\) is an integer for every sample. The left side of
\eqref{eq:restricted} is therefore at least
\[
 \Pr(\good)\,\dist\bigl(b^{-\kappa}cT^e,\Z\bigr)
       \ \longrightarrow\ \tfrac12
\]
by \eqref{eq:good}. This contradicts \eqref{eq:restricted} and
proves \eqref{eq:goal} when an occurring class has divergent
reciprocal sum. Together with the summable case in
Section~\ref{sec:tails}, it proves Theorem~\ref{thm:main}.

\section*{Verification}

An independent AI review via API checked the underlying research
argument, including the endpoint margin and the use of the
specialized degree in the half-integer contradiction. A separate
independent audit examined the mathematics and exposition of the
eleven-page draft of December~11, 2026. The auditor also checked
the proof of the signed sparse
input \cite[Theorem~1]{sparse} and reported no gap in
Theorem~\ref{thm:main} or Corollaries~\ref{cor:pairs}
and~\ref{cor:countable} of that draft.

The independent program's output was reproduced from the accompanying
archive. Its direct enumeration compares \eqref{eq:binomial} with
divisor counts for each of \(2{,}048\) integers and \(80\) patterns.
The \hyperref[par:checker]{reproduction instructions and array tests}
follow Lemma~\ref{lem:array}. The archive gives the full results
for both separators and for the row modulus \(q\rad(q)\).
These are finite checks of identities and congruences. The modulus
bounds, probability estimates and limiting contradiction are analytic.

\end{document}